\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\usepackage{tikz}
\definecolor{warm}{HTML}{994320}
\definecolor{ink}{HTML}{154F65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Online principal components with bounded complex steps},
 pdfauthor={Kunal Tyagi}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\allowdisplaybreaks[1]
\newcommand{\E}{\mathbb E}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\ii}{\mathrm i}
\newcommand{\Lk}{L_{n,k}}

\newcommand{\ort}{\operatorname{orth}}
\newcommand{\RR}{\mathbb R}

\newcommand{\Pp}{\mathbb P}
\newcommand{\Reg}{\mathcal R}

\newcommand{\head}[1]{\paragraph{#1}}
\newcommand{\tagline}[1]{\paragraph{#1.}}

\title{\bfseries Online principal components with\\ bounded complex steps\\[7pt]
\large\mdseries Optimal expected regret from played directions\\and confidence bounds with additional products}
\author{Kunal Tyagi\\[2pt]\small\href{mailto:hello.jay.tyagi@gmail.com}{\texttt{hello.jay.tyagi@gmail.com}}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}

In online rank-$k$ principal component analysis, a learner selects a real frame before observing the gain matrix. For an oblivious stream of positive semidefinite gains bounded by the identity, we attain the full-information minimax order of expected regret using only products with the $k$ played directions and $O(nk)$ stored real numbers. A bounded complex step and a fresh random angle each round give a logarithmic volume inequality from those products.
With arbitrary products on the current matrix, a different algorithm attains regret $O(m\sqrt{T(\log(n/m)+\log(1/\delta))})$ with probability at least $1-\delta$, where $m=\min(k,n-k)>0$. It uses $O((1+\log\log(e+T))\log(3/\delta))$ copies.
We also show why an expected bound alone can give little guidance about success probabilities. In dimension two, the worst-case probability that the single-step randomized Oja algorithm of Buzaglo and coauthors meets a sufficiently large constant multiple of $\sqrt{T\log T}$ is $\Theta(\sqrt{(\log T)/T})$. A single stream works for an interval of hidden steps and all initial directions. In a separate activation experiment, calibrated real Oja beat our played-frame learner on all 32 primary seeds.
\end{abstract}

\section{What can the learner observe?}\label{sec:base1}
Fix integers $T\ge1$ and $1\le k<n$ with $n\ge2$. The input is a sequence of real symmetric $n\times n$ matrices $0\preceq A_t\preceq I$, fixed before all learner randomness. On round $t$ the learner selects $E_t\in\RR^{n\times k}$, $E_t^\top E_t=I$. In the first model it receives only $A_t E_t$. In the second it may request arbitrary real matrix-vector products with the current matrix. Both forms of access end after the update. Its regret is
\[
 \Reg=\Lambda-\sum_{t=1}^T\tr(E_t^\top A_t E_t),
 \qquad \Lambda=\sum_{j=1}^k\lambda_j\left(\sum_t A_t\right).
\]
Eigenvalues of symmetric matrices and singular values are in decreasing order. The spectral variational principle identifies $\Lambda$ with the best single frame's total reward. At $k=n$ the projector is unique and regret is zero. Write
\[
 \Lk=\tfrac12\sum_{j=1}^k(H_{n-j}-H_{k-j}),\qquad
 H_d=\sum_{i=1}^{d}\tfrac1i,\quad H_0=0,\quad
 S=\sum_{t=1}^T\sum_{j=1}^k\lambda_j(A_t)^2 .
\]

\paragraph{Expected regret.}
We first give the result under the more restrictive model. All logarithms are natural unless a base is shown.
\begin{thm}\label{thm:played}
The played-frame algorithm of Section~\ref{sec:base3} with $X_t=A_t$ and $0<r\le1/2$ obeys
\[
 \E\Reg\le \frac{20r S}{3\pi}+\frac{4\Lk}{\pi r}.
\]
For $k\le n/2$ take $r=\min\{1/2,\sqrt{3\Lk/(5kT)}\}$. For $k>n/2$ use the centered update and radius in Section~\ref{sec:base9}. Together these choices give
\[
 \E\Reg\le C m\min\{T,\sqrt{T\log(n/m)}\},\qquad
 m=\min\{k,n-k\},
\]
for a universal constant $C$. The algorithm stores $O(nk)$ real numbers and uses exactly $k$ played-column products per round.
\end{thm}

\noindent We count real words, allow exact draws and specify a small spectral factorization as a primitive. Section~\ref{sec:base11} discusses implementation. Scalar reward feedback alone does not provide the required products. Section~\ref{sec:base10} gives a matching lower bound even under full information. No computational hardness assumption enters the proof.

\paragraph{High probability.}
For $0<\delta<1$ put $\beta=\log(3/\delta)$. With arbitrary products, Theorem~\ref{thm:confidence} yields regret of order at most
\[
 m\min\{T,\sqrt{T(\log(n/m)+\beta)}\}
\]
except on an event of probability at most $\delta$. Here and below the minimum uses the deterministic bound $mT$, which follows by comparing either the selected or the omitted subspaces. The algorithm runs $M=O((1+\log\log(e+T))\beta)$ copies in the nontrivial case. Each copy updates on every round. For trace at most one we offer separate upper bounds and leave a gap to the full-information benchmark~\cite{nie}.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lllc@{}}
\toprule
Guarantee & Product directions & Products per round & Stored reals\\
\midrule
Expected, spectral & Played frame & $k$ & $O(nk)$\\
Confidence, spectral & All copy frames & $\le 2mM$ & $O(nmM)$\\
Confidence, trace & All copy frames & $\le 2kM$ & $O(nkM)$\\
\bottomrule
\end{tabular}
\caption{Access after play. The spectral ensemble can encode a large action by its orthogonal complement. The fixed-action case needs no products.}
\label{tab:access}
\end{table}

The distinction in Table~\ref{tab:access} is observable already in one round. For any real played frame $E$ and unit $u\perp E$, the matrices $0$ and $uu^\top$ give the same product on $E$ and different products on $u$. Thus the observed columns alone need not determine the other copies' updates. This example makes no lower-bound claim about other algorithms.

\paragraph{Can we simply repeat a learner?}
Regret is signed. A rare draw with a large negative regret can conceal frequent large positive regrets. In Sections~\ref{sec:model}--\ref{sec:probability} we quantify this phenomenon for a particular real Oja law. Our lower bound leaves open the behavior of the played algorithm of Theorem~\ref{thm:played}. We evaluate that algorithm separately in Section~\ref{sec:base12}. On a fixed activation stream, calibrated real Oja beats it on all 32 paired seeds of the primary test.

\subsection{Where the proofs diverge}\label{sec:base2}
Buzaglo, Garber, Hazan and Shamir~\cite[Theorems~1 and~3]{bghs} analyze a real Oja iteration with one random step magnitude for the whole stream. Its expected spectral guarantee is of order
\[
 k\sqrt{T(1+\log(n/k))(1+\log T)}.
\]
Their oracle permits arbitrary products and their expected-regret algorithms already use the products on the played frame. Their proof extends the matrix product to complex steps and returns to positive real steps by harmonic averaging. They ask in their Section~6 about removing logarithmic factors. We address the expected spectral bound by executing an iteration with a different state and sampling law. Whether the original real algorithm needs its logarithm in expectation remains open here. Theorem~\ref{thm:probability} addresses its success probability. Theorem~\ref{thm:confidence} removes the horizon logarithm in the spectral regret bound under arbitrary current products, while retaining an iterated logarithm in the copy count.

\noindent Three issues separate this argument from a direct rounding of a complex update.
\head{1. The boundary derivative.}The derivative at zero of the determinant of a compressed product sees exactly the best fixed frame's reward. A finite right half-disk allows us to bound this derivative by an integral over a bounded arc. The derivative of the reflected Poisson kernel prescribes the sampling density. An exponential correction handles growth on the imaginary diameter.

\head{2. The real action.}A complex frame induces a fractional real projector. Rounding it to a real action can preserve the expected gain, but an ordinary rounding does not supply the two real products needed per complex column. We construct an analytic function whose boundary columns are scalar multiples of real played directions. Its value at zero is the complex frame. This permits a one-step subharmonic comparison against an ideal future product.

\head{3. High rank.}Playing the complement of a low-rank learner would generally require queries in the missing directions. Dividing the comparator determinant by the full determinant moves the complement into the analysis. A matching cancellation on the learner side charges only the missing dimension.

\paragraph{A common comparison.}
To see the relation, take $X_t=A_t$ for now and let $B\ge S$. Write $F(z)=(I+z A_T)\cdots(I+z A_1)$, $M(z)$ for the product of its $k$ largest singular values, $a=\Rea z>0$ and $r=|z|$. Set
\[
 U_B(z)=\frac{\log M(z)-a\Lambda+(B/2)\Rea(z^2)}{a}.
\]
Fixing $r$, sample $\arg z$ with density $2\cos^2\theta/\pi$ on $(-\pi/2,\pi/2)$. The half-disk comparison gives $\E U_B\ge0$. For a Haar complex starting frame $W_1$, let $D$ be its log-volume deficit against a leading right singular frame of $F$ as in Section~\ref{sec:base6}. The two comparisons are
\begin{align}
 \Reg^{\rm frac} &\le -U_B(z)+Ba+D/a,\label{eq:one}\\
 \E[\Reg^{\rm played}\mid z,W_1] &\le -U_B(z)+B(a+r^2/a)+D/a .\label{eq:two}
\end{align}
The ideal copy uses the real and imaginary products for its complex state. It satisfies~\eqref{eq:one} on each trajectory, before any sampling of real actions. Section~\ref{sec:scale} proves it for the ensemble budget, by a calculation valid for any $B\ge S$. The played algorithm uses one real product per column. Its extra randomness costs a quadratic term and introduces the conditional expectation in~\eqref{eq:two}. Sections~\ref{sec:base3}--\ref{sec:base7} prove this for $r\le1/2$. The high-rank refinement replaces the numerator by a log-volume difference.

\section{Learning from the played directions}
\subsection{The played-frame algorithm}\label{sec:base3}
Use $X_t=A_t$ for the basic result and $X_t=A_t-I/2$ for the high-rank result. Both products $X_tE_t$ are known once the played product arrives. Shifting by a multiple of the identity cancels from regret.

\head{Initialize once.}Draw an independent Haar complex $n\times k$ frame $W_1$ by thin QR of a matrix of independent standard circular complex Gaussians with positive real diagonal in the triangular factor. Independently draw
\[
 \theta\in(-\pi/2,\pi/2),\quad p_\Theta(\theta)=2\cos^2\theta/\pi,\qquad
 z=r e^{\ii\theta},\quad a=\Rea z.
\]
Keep this $z$ unchanged. Uniform proposals accepted with probability $\cos^2\theta$ give the specified density.

\head{Rotate the columns.}At each round choose a unitary change of basis on the right of $W_t$ so that $W_t^\top W_t$ becomes real nonnegative diagonal. This uses the Autonne--Takagi factorization of a complex symmetric matrix. Use any measurable tie convention. Write $W$ for the resulting frame. Each column has the form $w=sx+\ii b y$ with $s\ge b\ge0$, $s^2+b^2=1$. The nonzero real axes $x,y$ are unit and mutually orthogonal across all columns. Indeed $W^*W=I$ and the diagonal form give this by separating real and imaginary parts.

\head{Build the action.}Draw a fresh $u$ uniformly on the unit circle, independent of the past and initialization, common to the columns. When $b=0$ set $V_j=x$. Otherwise put
\[
 h=\sqrt{1+2s^2},\quad p=(s-b)/h,\quad q=(s+b)/h,\quad
 B_c(u)=\frac{c-u}{1-cu},\quad B_1\equiv1,
\]
\[
 V_j(u)=\frac h2\left((B_p+B_q)x+\frac{B_p-B_q}{\ii}y\right).
\]
Write $V_j=\gamma_j e_j$ with real unit $e_j$ as in Section~\ref{sec:base4}. Play $E_t=[e_j]$.

\head{Update.}After observing $A_t E_t$, form $X_t V=(X_t E_t)\diag(\gamma_j)$ and set
\[
 Y_t=W+z X_tV,\qquad W_{t+1}=\ort(Y_t).
\]
Here $\ort$ means any orthonormal basis of the column space.

\subsection{Two moments from one real direction}\label{sec:base4}
A real projector can have the correct expected gain even if it provides too little information to update a complex state. The next lemma couples the action to a complex scalar for each column. The first moment controls the update and the second controls the reward.

\begin{lemma}[One observed product per column]\label{lem:lift}
For the rotated frame $W$ in Section~\ref{sec:base3}, $V(u)$ is holomorphic on a neighborhood of the closed disk and $V(0)=W$. On the circle its columns are scalar multiples of a real orthonormal frame $E_t$. With $P=\Rea(WW^*)$,
\[
 \E_u V=W,\qquad \E_u E_t E_t^\top=P,\qquad \E_u VV^*\preceq3P .
\]
For $r\le1/2$ and $\|X_t\|\le1$, $W+zX_t V(u)$ has full column rank throughout the closed disk.
\end{lemma}
\begin{proof}
Fix a round and condition on the past and $z$. For $b>0$, we have $0\le p\le q\le1$ because $h^2-(s+b)^2=2s(s-b)$. Each $B_c$ is holomorphic through the closed disk, including the constant convention at $c=1$. Substitution gives $V_j(0)=w_j$. On the circle write $B_p=e^{\ii\alpha}$, $B_q=e^{\ii\beta}$. Then
\[
 V_j=h e^{\ii(\alpha+\beta)/2}
 \left(\cos\frac{\alpha-\beta}{2}\,x+\sin\frac{\alpha-\beta}{2}\,y\right).
\]
Either consistent sign yields the same update. The real directions are orthonormal by the disjoint axes. In code one can normalize the larger of the real and imaginary parts of $V_j$ and set $\gamma_j=e_j^\top V_j$.

\head{The two identities.}Center evaluation gives $\E_u V=W$. To compute the second moment use
\[
 B_c(u)=c-(1-c^2)\sum_{\ell\ge1}c^{\ell-1}u^\ell\qquad (c<1).
\]
Orthogonality of circle monomials yields
\[
 \E_u B_p\overline{B_q}=pq+\frac{(1-p^2)(1-q^2)}{1-pq}
 =1-\frac{(p-q)^2}{1-pq}=1-2b^2.
\]
The identity holds separately at $q=1$ since then $p=0$. The result is real, so in the $x,y$ plane the expected action projector has diagonal $(s^2,b^2)$ and off-diagonal zero. Summing, including the constant real columns,
\[
 \E_u E_t E_t^\top=P:=\Rea(WW^*),\qquad \E_u VV^*\preceq3P .
\]
Here $0\preceq P\preceq I$ and $\tr P=k$. Accordingly the expected gain against any real symmetric $X$ is $\tr(W^*XW)$.

\head{Rank safety.}On the circle $\|V\|\le\sqrt3$ by orthogonality. This extends to the disk by the maximum principle on scalar matrix elements between unit vectors. Thus every $Y_t$ has least singular value at least $1-\sqrt3/2>0$ when $\|X_t\|\le1$ and $r\le1/2$.
\end{proof}

\subsection{Differentiating the half-disk comparison}\label{sec:base5}
\begin{prop}[Boundary derivative]
Let $h$ be holomorphic on a neighborhood of the closed right half-disk of radius $r$, with $h(0)=1$ and $|h(\ii y)|\le1$ on the diameter. Let $f$ be a continuous upper bound on $\log|h|$ on the right arc, nonpositive at its endpoints. With $a,\theta$ as in Section~\ref{sec:base3},
\[
 \Rea h'(0)\le \frac{2}{\pi r}\int_{-\pi/2}^{\pi/2}
 f(\theta)\cos\theta\,d\theta
 =\E_\theta\frac{f(\theta)}{a}.
\]
\end{prop}
\begin{proof}
Take a continuous cutoff $0\le c_\epsilon\le1$ equal to zero at the endpoints and one away from their $\epsilon$-neighborhoods. Replace $f$ by $\max(f,c_\epsilon f)$, a larger function vanishing at the endpoints. At an endpoint the modified value is $\max(f,0)=0$ because $f\le0$ there. Thus odd reflection across the imaginary axis is continuous even if the original endpoint value was negative. Its Poisson extension to the disk vanishes on the diameter and majorizes the subharmonic $\log|h|$ in the half-disk by the maximum principle. Zeros give value $-\infty$ and are harmless. At the origin both functions vanish and the latter is smooth there. Differentiate from the right. The derivative of the disk Poisson kernel at zero is $2\cos\theta/r$. The normalized full-circle integral doubles the right-arc contribution. Bounded convergence removes the cutoff.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=.88, font=\small]
 \fill[ink!6] (0,-2) arc(-90:90:2) --cycle;
 \draw[->,gray](-2.45,0)--(2.52,0) node[below,black] {$\Rea z$};
 \draw[->,gray](0,-2.22)--(0,2.45) node[right,black] {$\Ima z$};
 \draw[ink,very thick] (0,-2) arc(-90:90:2);
 \draw[gray,dashed,thick] (0,2) arc(90:270:2);
 \draw[ink] (0,0)--(35:2);
 \draw[ink] (.65,0) arc(0:35:.65) node[midway,right] {$\theta$};
 \draw[gray,densely dotted] (35:2)--(145:2);
 \fill[ink] (35:2)circle(1.7pt)node[above right]{$r e^{\ii\theta}$};
 \fill[black] (145:2)circle(1.7pt)node[above left]{$-r e^{-\ii\theta}$};
 \node[below left] at (0,0){$0$};
 \node[right] at (0.1,-1.12){$f$};
 \node[left] at (-.1,-1.12){$-f$};
 \begin{scope}[shift={(5.6,-1.4)},x=1.38cm,y=1cm]
 \draw[gray,->] (-1.77,0)--(1.94,0) node[right,black]{$\theta$};
 \draw[gray,->] (0,0)--(0,3.15);
 \draw[very thick,ink,domain=-1.570796:1.570796,samples=70] plot (\x,{2.15*cos(deg(\x))^2});
 \foreach \x/\v in {-1.571/{-\pi/2},0/{0},1.571/{\pi/2}}{\draw(\x,.07)--(\x,-.07)node[below]{$\v$};}
 \node[above left] at (0,2.15){$2/\pi$};
 \node[above right,ink] at (.61,1.67){$p_\Theta$};
 \end{scope}
\end{tikzpicture}
\caption{The phase distribution comes from reflection. The left arc carries the negative of the adjusted boundary values on the right, forcing the harmonic extension to vanish on the diameter. Differentiating the kernel supplies one cosine. Dividing the payoff by $a=r\cos\theta$ supplies the other in the sampling density.}
\label{fig:phase}
\end{figure}
\head{Application.}Figure~\ref{fig:phase} illustrates the averaging rule. Let $F(z)=(I+z A_T)\cdots(I+z A_1)$, $M(z)=\prod_{j\le k}\sigma_j(F(z))$, and let $D_*$ be a fixed optimal real frame. Use
\[
 h(z)=\det(D_*^\top F(z)D_*)\exp(Sz^2/2).
\]
Its derivative at zero is $\Lambda$ since $F\,'(0)=\sum_t A_t$ and the derivative of determinant at identity is trace. Compression bounds the minor by $M$. On the diameter submultiplicativity of exterior norms gives $\log M(\ii y)\le Sy^2/2$, using $\log(1+x)\le x$. Hence $f=\log M+(Sr^2/2)\cos(2\theta)$ works, including the endpoints. Integrating $\cos\theta\cos(2\theta)$ gives $2/3$. For $B\ge S$, the same argument with $B$ in place of $S$ gives $\E_\theta U_B\ge0$. At $B=S$ we obtain
\[
 \Lambda\le\E_\theta[\log M(z)/a]+2Sr/(3\pi).
\]

\subsection{The initial overlap and its exact price}\label{sec:base6}
For a full column rank matrix $Y$ define $\vol(Y)=\sqrt{\det(Y^*Y)}$. This is the Euclidean norm of the exterior product of the columns. All log-volumes below are real. Matrices $I+zX_t$ are invertible in the half-disk for our radii. In this section $F$ can be any fixed invertible complex matrix and $M$ the product of its leading $k$ singular values.

\begin{prop}[Haar overlap]
For a Haar complex frame $W_1$ independent of $F$,
\[
 \E\log\vol(FW_1)\ \ge\ \log M-\Lk .
\]
\end{prop}
\begin{proof}
Choose leading left and right singular frames $Q,R$ measurably from one singular decomposition of $F$ alone. Put $D=-\log|\det(R^*W_1)|$. Projection does not increase volume, giving
\[
 \vol(FW_1)\ge|\det(Q^*FW_1)|=M|\det(R^*W_1)|.
\]
By unitary invariance take $R$ to select the first $k$ coordinates. Equivalently in law, $W_1=G(G^*G)^{-1/2}$ with $G$ a standard complex Gaussian matrix, scaled to unit second moments. Then
\[
 \log|\det(R^*W_1)|=\log\vol(R^*G)-\log\vol(G).
\]
For a $d\times k$ Gaussian matrix the squared successive QR pivot lengths have gamma laws of shape $d-j+1$ and unit scale. Indeed, condition on the earlier columns and project onto their orthogonal complement. The projected squared norm is a sum of independent unit exponentials. The mean log of a gamma variable of integer shape $s$ equals $H_{s-1}$ plus a constant independent of $s$, by integration by parts. Subtract the two sums and divide by two to obtain $-\Lk$. In particular $\E[D\mid F]=\Lk$.
\end{proof}

\head{Dependence on the rank.}Writing $L=\Lk$, summation gives
\[
 2L=nH_n-kH_k-(n-k)H_{n-k}
 \le m(1+\log(n/m)).
\]
The identity is symmetric in $k,n-k$. Bound $m(H_n-H_m)$ by $m\log(n/m)$ and $(n-m)(H_n-H_{n-m})$ by $m$. Conditional on any fixed phase, the right frame selects a deterministic subspace, and Haar invariance makes the entire deficit law the same for all such subspaces. Thus its distribution does not depend on the phase. Neither an eigenvalue gap nor a common choice of singular frame across phases is required.

\subsection{Learning through a noisy update}\label{sec:base7}
Condition on $z$. Put $K_t=I+zX_t$, $G_t=K_T\cdots K_{t+1}$ and $G_T=I$. Thus $G_0=F$ for $X_t=A_t$. The future factors are deterministic. This is the point where a fixed stream matters.

\head{Lower comparison.}Given the past, $G_tY_t(u)$ is holomorphic in the disk. Log-volume is subharmonic, since it is log norm of a holomorphic vector of minors. One can also project this vector onto its unit direction at zero and apply scalar Jensen. Since $Y_t(0)=K_t W$,
\[
 \E_u\log\vol(G_tY_t)\ge\log\vol(G_{t-1}W).
\]
Factoring $Y_t$ into the next frame and a square factor splits the left log-volume into $\log\vol(Y_t)+\log\vol(G_tW_{t+1})$. Right unitary rotations change neither volume. Summing conditional expectations telescopes, giving
\[
 \E\left[\sum_t\log\vol(Y_t)\mid z\right]
 \ge \E[\log\vol(G_0W_1)\mid z]\ge\log M(G_0)-L .
\]
Here $M(G_0)$ denotes the leading singular volume. This proof only needs analyticity of one unnormalized step. No future QR map must be analytic.

\head{Upper comparison.}With $X_t=A_t$, apply $\log\det B\le\tr(B-I)$ to $B=Y_t^*Y_t$. Conditional on the past,
\[
 \E_u\log\vol(Y_t)
 \le a\,\tr(W^*A_t W)+\frac{r^2}{2}\tr(A_t^2\E_u VV^*)
 \le a\,\E_u\tr(E_t^\top A_t E_t)+\frac{3r^2}2 S_t ,
\]
where $S_t=\sum_{j\le k}\lambda_j(A_t)^2$. The last step uses Section~\ref{sec:base4} and the variational principle. The lower comparison can also be conditioned on $(z,W_1)$ throughout, replacing $L$ on its right by $D$. Using $B\ge S$ then gives~\eqref{eq:two}, since $(3r^2+\Rea(z^2))/2=r^2+a^2$. For the expected bound take $B=S$, divide the two comparisons by $a$ and average. Since $\E(1/a)=4/(\pi r)$, Section~\ref{sec:base5} yields
\[
 \E\Reg\le\frac{2rS}{3\pi}+\frac{6rS}{\pi}+\frac{4L}{\pi r}.
\]
This proves the first assertion. The cap ensures bounded log-volumes before dividing by the integrable angle factor.

\subsection{High rank without extra queries}\label{sec:base8}
Now $X_t=A_t-I/2$, $\rho=1/2$ and $k>n/2$. Put $m=n-k$, $S_{m,t}=\sum_{j\le m}\sigma_j(X_t)^2$ and $F=K_T\cdots K_1$. Use a best real frame $D_*$ for the centered gains. Section~\ref{sec:base5} applies to
\[
 h(z)=\frac{\det(D_*^\top F(z)D_*)}{\det F(z)}.
\]
The denominator is nonzero throughout a neighborhood of the half-disk since $r\|X_t\|\le1/4$ for every factor. On the imaginary diameter each factor has least singular value at least one. Consequently the ratio of $M(F)$ to $|\det F|$ is at most one there. With $\Lambda_X$ the best centered reward we get
\[
 \Lambda_X-\sum_t\tr X_t\le
 \E_\theta\frac{\log M(F)-\log|\det F|}{a}.
\]

\head{Isolate the noise.}Suppress $t$ and put $\Delta=V-W$, $K=I+zX$, $Q=K^*K$. The random update is $Y=KW+zX\Delta$. Since $\E_u\Delta=0$, the tangent bound for log determinant at $W^*QW\succeq(1-r\rho)^2I$ gives
\[
 \E_u\log\vol Y
 \le\log\vol(KW)+\frac{r^2}{2(1-r\rho)^2}\E_u\|X\Delta\|_F^2.
\]
In detail, the expected difference of the two Gram matrices is $r^2\E_u\Delta^*X^2\Delta$. Taking its trace against $(W^*QW)^{-1}$ gives the bound after division by two.

\head{Only $m$ columns need noise.}All $k$ real axes $x_j$ and all nonzero $y_j$ are mutually orthogonal. Thus at most $m$ columns have $b_j>0$. On the others $\Delta_j=0$. On a noisy column Section~\ref{sec:base4} gives
\[
 \E_u\|X\Delta_j\|^2=(h_j^2-1)w_j^*X^2w_j .
\]
Use $h_j^2-1\le2$ and orthonormality of the complex columns to bound the sum by $2S_{m,t}$. The constant branch for an exactly real column is essential here.

\subsection{Extracting the high-rank rate}\label{sec:base9}
Let $U$ complete $W$ to a unitary matrix. Only the proof uses $U$. The Schur complement in this basis gives
\[
 \log\vol(KW)-\log|\det K|=\tfrac12\log\det(U^* Q^{-1} U).
\]
Indeed $\det(W^*QW)/\det Q=\det(U^*Q^{-1}U)$. Thus the log-volume after dividing by the full determinant is controlled by an $m\times m$ minor. The learner never forms this minor or queries a direction in $U$. For a real eigenvalue $\lambda$ of $X$,
\[
 (1+2a\lambda+r^2\lambda^2)^{-1}\le(1+a\lambda)^{-2}
 \le1-2a\lambda+\frac{3a^2\lambda^2}{(1-r\rho)^2}.
\]
For the second inequality use $(1+x)^{-2}-(1-2x)=x^2(3+2x)/(1+x)^2$, separating the two signs of $x$. The log-trace bound and Section~\ref{sec:base8} yield
\begin{align*}
 \E_u\log\vol(Y)-\log|\det K|
 &\le a\big(\tr(W^*XW)-\tr X\big)
    +\frac{(r^2+3a^2/2) S_{m,t}}{(1-r\rho)^2}.
\end{align*}
Sum, use the lower comparison of Section~\ref{sec:base7} and the determinant quotient of Section~\ref{sec:base8}. The full log determinants cancel exactly. Since $\E a=8r/(3\pi)$,
\[
 \E\Reg\le \frac{8r\sum_t S_{m,t}}{\pi(1-r/2)^2}+\frac{4L}{\pi r}.
\]
Choose $v=\min\{2/3,\sqrt{2L/(mT)}\}$ and $r=v/(1+v/2)$. With $\sum S_{m,t}\le mT/4$ the right side becomes at most
\[
 (2mT/\pi)(v+v^2/2)+(4L/\pi)(1/v+1/2).
\]
Without truncation this equals $4(\sqrt{2mTL}+L)/\pi$. When truncated, that last expression exceeds the trivial $mT$ bound. The latter follows by comparing missing subspaces. Similarly for $k\le n/2$, Section~\ref{sec:base7} and $S\le kT$ give $(8/\pi)\sqrt{5kTL/3}$ when uncapped, and the trivial $kT$ suffices otherwise. The high-rank cap binds for $L\ge2mT/9$. Otherwise $L\le\sqrt{mTL}$. Since $\log(n/m)\ge\log2$, Section~\ref{sec:base6} gives Theorem~\ref{thm:played}.

\subsection{Why the order cannot improve}\label{sec:base10}
We give a short proof of the known full-information order~\cite{nie} to make the horizon and rank conventions explicit. It uses a fixed input distribution over diagonal gains. For $k=m\le n/2$ let
\[
 q=\min\{T,\lfloor\log_2(n/m)\rfloor\}.
\]
Split the rounds into $q$ blocks with lengths $d_j$ differing by at most one. Allocate $m$ coordinates to each of the $2^q$ sign patterns $b\in\{-1,1\}^q$. This fits since $m2^q\le n$. Draw independent fair signs $\epsilon_t$ before play. Within block $j$, assign each copy of $b$ the diagonal entry
\[
 (1+b_j\epsilon_t)/2 .
\]
Any unused coordinate gets zero. Every matrix is positive semidefinite with operator norm at most one.

\head{The learner.}Even with the entire history of matrices, the next sign is independent of the decision. Each coordinate therefore contributes conditional expected reward at most half its projector weight. The weights are nonnegative and sum to $m$. Total expected reward is at most $mT/2$.

\head{The comparator.}A fixed projector onto the $m$ copies of the best sign pattern earns
\[
 mT/2+(m/2)\sum_{j=1}^q|Z_j|,
 \qquad Z_j=\sum_{t\text{ in block }j}\epsilon_t .
\]
By H\"older's inequality and $\E Z_j^4=3d_j^2-2d_j$,
\[
 \E|Z_j|\ge\frac{(\E Z_j^2)^{3/2}}{(\E Z_j^4)^{1/2}}\ge\sqrt{d_j/3}.
\]
Each $d_j\ge T/(2q)$, giving expected regret at least $m\sqrt{qT}/(2\sqrt6)$. Averaging fixes a single stream achieving this lower bound against the specified randomized learner.

\head{Large rank.}For $k>n/2$ give the learner $I-A_t$ and compare its projector $P_t$ to the complementary projector on the initial stream. The reward difference $k-\tr A_t$ is independent of the action. This lower-bound reduction uses full information and so also limits the more restricted oracle in Theorem~\ref{thm:played}.

\subsection{Unrestricted queries and implementation}\label{sec:base11}
\tagline{A simpler learner with two products per direction}
If arbitrary queries are permitted, update $Y=(I+zA_t)W$. A real action with expected projector $\Rea(WW^*)$ is obtained by Section~\ref{sec:base4} or by picking $x$ with probability $s^2$ and $y$ otherwise in each orthogonal plane. This rounding is independent of the state update. The lower comparison in Section~\ref{sec:base7} is now an equality before the initial overlap bound, and the upper comparison uses $W$ in place of $V$. Thus
\[
 \E\Reg\le\frac{8rS}{3\pi}+\frac{4L}{\pi r}.
\]
This holds for any $r>0$ because $I+zA_t$ is invertible with singular values at least one. Take $r=\sqrt{3L/(2S_0)}$ for a known positive upper bound $S_0$ on $S$. The second complex control in the trial replaces $z$ by $e^z-1$ in this update. It uses a scalar exponential. We need no theoretical claim about that control for Theorem~\ref{thm:played}.

\tagline{Which resources are counted}
The played algorithm stores a constant number of $n\times k$ real arrays and $k\times k$ factors. No operation needs a dense $n\times n$ learner matrix. Each observed column is a real matrix-vector product. A thin QR and multiplication by the small basis change have conventional dense numerical cost $O(nk^2)$. We also require a Takagi factorization of a $k\times k$ complex symmetric matrix. Standard dense numerical algorithms for this step cost on the scale of $k^3$. The exact theorem allows this spectral primitive and makes no bit-complexity guarantee. At rank one a column phase makes $w^\top w$ real nonnegative. When $w^\top w=0$ no rotation is needed.

\tagline{Trace-bounded inputs}
If $\tr A_t\le1$ then $S\le T$ and the per-round regret is at most one. Using $T$ in place of $kT$ in the basic radius yields order $\min\{T,\sqrt{TL}\}$. The diagonal construction of Section~\ref{sec:base10} can have large trace. It does not prove optimality for this narrower input class.

\section{From one real step to many scales}\label{sec:model}
To understand the need for a separate confidence argument, we now examine the real iteration that motivates the question. In this section and through Section~\ref{sec:probability}, $U$ denotes a uniform scalar, unrelated to the function $U_B$. The input conventions of Section~\ref{sec:base1} still apply.
\paragraph{One draw.}
Algorithm~1 in~\cite{bghs} starts with a uniform real direction $v_1$. Independently draw $U$ uniform on $(0,1)$ and keep the same $\mu=s/U$ through all rounds. Play $v_t$ and update by
\[
 v_{t+1}=\frac{(I+\mu A_t)v_t}{\|(I+\mu A_t)v_t\|},\qquad
 s=\min\left\{1,\sqrt{\frac{2+\log n}{T(1+\log T)}}\right\}.
\]
Theorem~1 of~\cite{bghs} implies $\E\Reg\le C_0\sqrt{T\log T}$ at $n=2$ and $T\ge2$ for some absolute constant $C_0$. This is the only external regret bound needed for the probability estimate below.

\paragraph{Many scales.}
Algorithm~2 in~\cite{bghs} instead uses independent steps $\eta^V/U$ with $U,V$ independent uniforms and a capped base $\eta$. Each copy receives its own products. Exponential weights combine the copies using all their gains. Theorem~2 there gives order $\sqrt{T(\log n\log T+\log(1/\delta))}$ with order $\log T\log(2/\delta)$ copies. The extra random exponent is a substantive change.

\paragraph{The question.}
Can one omit this change, simply repeating the first algorithm? Even the best of a logarithmic number of its runs can fail with probability approaching one. In Section~\ref{sec:confidence} we change both the update and the distribution of scales to sharpen the confidence guarantee. Sections~\ref{sec:interval} and~\ref{sec:probability} use only two dimensions.
Section~\ref{sec:confidence} treats arbitrary dimension and rank.
The two results use different algorithms. All streams are fixed
in advance. The lower bound applies to a specified law and gives
no general lower bound on memory.

\section{An interval of bad steps}\label{sec:interval}
\begin{thm}\label{thm:interval}
For $0<10s\le\epsilon\le1$ and integer $T\ge1$, there is one deterministic stream of two-dimensional rank-one orthogonal projectors such that, for every fixed $\mu\in[s,s/\epsilon]$ and every unit initialization, normalized Oja has
\[
 \Reg\ \ge\ \epsilon T/16-6/s .
\]
The stream depends on $s,\epsilon,T$, independently of $\mu$ within the given interval.
\end{thm}
\paragraph{Construction.}
Use the traceless involutions
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 J=cZ+\sqrt{1-c^2}\,X,\qquad c=1-h^2/2,\quad h=\epsilon/2 .
\]
They obey $XZ=-ZX$ and $\|J-Z\|=h$. Each $P(B)=(I+B)/2$ is a rank-one projector for $B=X,-Z,-X,J$. Use these four projectors in that order, each for $\ell=\lfloor\epsilon/s\rfloor$ rounds. Repeat $N=\lfloor T/(4\ell)\rfloor$ complete cycles, then pad the remaining rounds with the projector onto a leading eigenvector of $J-Z$. The sum per cycle is $2\ell I+\ell(J-Z)/2$. The same fixed direction earns $2\ell+\ell h/2$ on every cycle and one on each padding round.

\paragraph{Exact product.}
Let $u=\log(1+\mu)$ and $y=\ell u/2$. Since $I+\mu P(B)=\exp(uP(B))$, the cycle product in chronological application order is $e^{4y}G$, where
\[
 G=e^{yJ}e^{-yX}e^{-yZ}e^{yX},\qquad \det G=1.
\]
Write $t=\tr(G)/2$. Using $e^{yB}=\cosh y\, I+\sinh y\,B$ and the anticommutation identity gives
\[
 t=\cosh^2 y-c\cosh(2y)\sinh^2 y
   =1-\left[2c\sinh^2 y-(1-c)\right]\sinh^2 y .
\]
Indeed $e^{-yX}Ze^{yX}$ has symmetric part $\cosh(2y)Z$ and a skew part whose trace pairing with the symmetric matrix $J$ vanishes.

\subsection{Power bounds and the finite horizon}\label{sec:power}
\begin{proof}[Proof of Theorem~\ref{thm:interval}]
The step interval gives $2\epsilon/5\le y\le1/2$. Indeed $\ell\ge0.9\epsilon/s$, $u\ge s/(1+s)$ and $s\le0.1$. Thus $h\le5y/4$ and $c\ge7/8$. The trace identity gives
\[
 1-t\ge(7/4-25/32)y^4\ge0.96y^4,\qquad
 t\ge1-2\sinh^4(1/2)>0 .
\]
The product's first-order term is $y(J-Z)$. Bounding the higher coefficients by the corresponding scalar series for $e^{4y}$ gives
\[
 \|G-I\|\le yh+8y^2 e^{4y}<61y^2,\qquad
 \|G-tI\|\le2\|G-I\|.
\]
For $\phi=\arccos t$, we have $\sin\phi\ge\sqrt{0.96}\,y^2$. Cayley--Hamilton therefore yields, for every integer $a\ge0$,
\[
 G^a=\cos(a\phi)I+\frac{\sin(a\phi)}{\sin\phi}(G-tI),
 \qquad \|G^a\|\le130 .
\]
This uniform bound also controls starting directions close to an eigenvector of a partial product. It needs no convergence of an eigenbasis.

For a unit direction $v$ let $g=v^\top P v$. Concavity of log gives the one-round inequality
\[
 \log\|(I+\mu P)v\|=\tfrac12\log(1-g+g e^{2u})\ge ug .
\]
The left sides telescope through normalization. The learner earns at most $(4Ny+\log130)/u=2N\ell+\log(130)/u$ over the complete cycles. The comparator cannot lose on the padding. Consequently
\[
 \Reg\ge N\ell h/2-\log(130)/u
 \ge\epsilon T/16-\epsilon\ell/4-\log(130)/u
 \ge\epsilon T/16-6/s .
\]
The last step uses $\ell\le1/s$ and $u\ge s/1.1$.
\end{proof}
The proof is deterministic. It makes no assertion about a fixed positive regret fraction when the probability excluded from the step law shrinks to zero.

\section{Sharp probability and amplification}\label{sec:probability}
For Algorithm~1 of~\cite{bghs} at $n=2$, write $q_T(B)$ for the infimum over fixed gain streams of $\Pp\{\Reg\le B\}$, including both the step and the initial direction in the probability. The conclusion is unchanged if we restrict the infimum to streams of rank-one projectors.

\begin{thm}\label{thm:probability}
For sufficiently large $T$, uniformly for $B\ge C_1\sqrt{T\log T}$,
\[
 q_T(B)=\Theta(\min\{1,B/T\}),
\]
where $C_1$ is an absolute constant. At $B=o(T)$ in this range, the number of independent runs needed for at least one to succeed with probability $1-\delta$ on every fixed stream is of order
\[
 1+(T/B)\log(1/\delta)
\]
for $0<\delta<1$.
\end{thm}
\begin{proof}
Let $p$ be a given stream's probability of success. Regret is always at least $-T$. Thus $\E\Reg\ge B(1-p)-Tp$. Use Section~\ref{sec:model} with $C_1\ge2C_0$ to obtain
\[
 p\ge\frac{B-C_0\sqrt{T\log T}}{T+B}\ge\frac{B}{2(T+B)} .
\]
In the opposite direction set $\epsilon=32(B+6/s)/T$. For large $T$ this exceeds $10s$. If $\epsilon\le1$, apply Theorem~\ref{thm:interval}. Whenever $U\ge\epsilon$, the step $\mu=s/U$ is in the bad interval and regret is at least $2B+6/s>B$. Hence $q_T(B)\le\epsilon$. Since $1/s=O(\sqrt{T\log T})=O(B)$, the same order upper bound follows trivially when $\epsilon>1$. This proves the first assertion.

The supremum of the probability of all $M$ independent runs missing is exactly $(1-q_T(B))^M$, by continuity even if the infimum is not attained. Use $q\le-\log(1-q)\le2q$ for $0<q\le1/2$ and round up.
\end{proof}
This lower bound applies even if a selector sees the entire sequence before choosing one run. It says nothing by itself about a learner allowed to switch between runs during play.

\subsection{Implications for expert aggregation}\label{sec:experts}
Consider independent copies updated regardless of sampled master actions. Conditional on their seeds and a fixed stream, all gains $g_{ti}\in[0,1]$ are deterministic. With prior $\pi$ of total mass one, fixed rate $\alpha>0$ and $G_{ti}=\sum_{s\le t}g_{si}$, choose weights proportional to $\pi_i e^{\alpha G_{t-1,i}}$. Write $p_t$ for this distribution. Its cumulative fractional gain $R$ obeys
\begin{equation}\label{eq:weights}
 G_{Ti}-\frac{\log(1/\pi_i)}{\alpha}-\frac{\alpha T}{8}
 \le R=\sum_t p_t^\top g_t
 \le \max_i G_{Ti}.
\end{equation}
Indeed, the increment of $\alpha^{-1}\log\sum_i\pi_i e^{\alpha G_{ti}}$ lies between $p_t^\top g_t$ and $p_t^\top g_t+\alpha/8$ by Jensen and Hoeffding. Summing gives both inequalities. The right inequality is a known best-case fact for fixed-rate exponential weights~\cite{guzman,gofer}.

\paragraph{Lower side.}
For $B=o(T)$ in Theorem~\ref{thm:probability}'s range, take the bad stream at threshold $2B$, with $\epsilon=32(2B+6/s)/T$. With probability at least $(1-\epsilon)^M$ all $M$ copies have regret above $2B$. The right inequality in~\eqref{eq:weights} transfers this to fractional regret. Independent master sampling each round then yields actual regret above $B$ with probability at least
\[
 (1-\epsilon)^M(1-\exp(-2B^2/T)).
\]
Thus for $0<\delta\le1/2$ the target failure level $\delta$ requires $\Omega((T/B)\log(1/\delta))$ copies. This conclusion is specific to the given base law and master.

\paragraph{Upper side.}
For $B\ge6C_0\sqrt{T\log T}$ each copy reaches $B/3$ with probability at least $B/(6T+2B)$. Use $M=\lceil(6T/B+2)\log(2/\delta)\rceil$, uniform prior and $\alpha=\sqrt{8\log M/T}$. Except with probability $\delta$, some copy succeeds and the sum of expert and sampling costs is at most
\[
 \sqrt{(T/2)\log M}+\sqrt{(T/2)\log(2/\delta)} .
\]
This is at most $2B/3$ when $B$ exceeds a sufficiently large multiple of $\sqrt{T(\log T+\log(2/\delta))}$. Thus the copy orders match for $B=o(T)$ in this range and $0<\delta\le1/2$.

\section{Confidence from arbitrary current products}\label{sec:confidence}
We now allow arbitrary matrix-vector products after each play, as in~\cite{bghs}. Under spectral gains and original rank above $n/2$, run at the complementary rank $m=n-k$ on $I-A_t$ and play the complement. For every omitted rank-$m$ projector $P$,
\[
 \tr((I-P)A_t)=\tr A_t-m+\tr(P(I-A_t)).
\]
The first two terms cancel in regret, so the learner needs no trace query. The product on any working vector $u$ is $u-A_tu$. This reduction can require precisely the products missing from played-frame feedback. Henceforth $k$ denotes the working rank, and $A_t,\Lambda$ refer to the working gains and comparator. Take $d=k$ in the spectral setting. Alternatively, under $\tr A_t\le1$ use the original rank and $d=1$. Suppose $1\le k<n$ and define
\[
 S=dT,\quad L=\tfrac12\sum_{j=1}^k(H_{n-j}-H_{k-j}),\quad
 W=\sqrt{SL},\quad r_0=\sqrt{L/S},\qquad
 \beta=\log(3/\delta),
\]
where $H_j=\sum_{i=1}^j1/i$ and $H_0=0$. We have $L/d\ge1/4$. For $k\le n/2$, each difference contains at least $k$ terms whose first $k$ denominators are at most $2k$. For trace gains, $2L\ge H_k$ by taking $n=k+1$. When $r_0\ge1$, use a fixed coordinate frame every round without querying the oracle. Its regret is at most $S\le W$. For the rest of this section suppose $r_0<1$ and set
\[
 N=\lceil\log_4(1/r_0)\rceil,\quad r_j=4^j r_0,\qquad
 M=\lceil 6H_N\beta\rceil .
\]
\begin{thm}\label{thm:confidence}
For $r_0<1$ and every fixed stream the following ensemble of $M$ copies has probability at least $1-\delta$ of regret at most
\[
 9W+d\sqrt T\left[
 \frac{\log(42\beta/\delta)}{\sqrt{8\beta}}+\sqrt{\beta/8}+\sqrt{\beta/2}\right].
\]
Its state uses $O(nkM)$ real words. Its updates use at most $2kM$ real products per round.
\end{thm}
For spectral gains $2L\le k(1+\log(n/k))$ at the working rank by Section~\ref{sec:base6}, and $\log(42\beta/\delta)=\beta+\log(14\beta)=O(\beta)$. This gives the rate in Section~\ref{sec:base1}. Since $r_0\ge1/(2\sqrt T)$, $H_N=O(1+\log\log(e+T))$. At spectral rank one the bound has order $\sqrt{T(\log n+\log(1/\delta))}$. The arithmetic model permits real draws and thin spectral factorizations. The claim concerns regret and storage, without asserting a wall-clock improvement.

\subsection{The copies and two analytic estimates}\label{sec:copies}
Independently for each copy draw $j\in\{0,\ldots,N-1\}$ with probability $1/((j+1)H_N)$, a phase $\theta$ with density $2\cos^2\theta/\pi$ on $(-\pi/2,\pi/2)$, and a Haar complex frame $Q_1$. These three draws are mutually independent. Keep $z=r_je^{\ii\theta}$ fixed and write $x=\Rea z$. On round $t$ the copy has fractional reward $g_t=\tr(Q_t^* A_t Q_t)\in[0,d]$ and updates by
\[
 Q_{t+1}=\ort((I+z A_t)Q_t).
\]
Use separate products for the real and imaginary parts. Section~\ref{sec:actions} specifies the prior and real actions. Neither sampled actions nor other copies affect these updates.

\paragraph{Product.}
Let $F(z)=(I+zA_T)\cdots(I+zA_1)$ and $V(z)=\prod_{i\le k}\sigma_i(F(z))$. Put
\[
 h(z)=\log V(z)-\Lambda x+\tfrac S2\Rea(z^2),\qquad U(z)=h(z)/x,\quad x>0.
\]
This $U$ is unrelated to the uniform variable in Section~\ref{sec:model}. The log norm of the $k$th exterior power is subharmonic by comparison with a norming scalar matrix element at each center. On the right half-plane every factor is invertible. Exterior submultiplicativity and $\log(1+a)\le a$ give
\[
 \log V(z)\le Sx+S|z|^2/2,\qquad U(z)\le S-\Lambda+Sx .
\]
Indeed both the sum of the leading $k$ eigenvalues and the sum of their squares are at most $d$ per round. In particular $h\le0$ on the imaginary axis.

\paragraph{Angular mean.}
For any fixed radius, $\E_\theta U\ge0$ by Section~\ref{sec:base5}, now with budget $dT$ and the working gains. This comparison uses positive semidefinite gains and so holds at all the radii below. The restriction $r\le1/2$ protected the played update.

\subsection{The reflected kernel}\label{sec:kernel}
Write $U_+=\max(U,0)$ and $U_-=\max(-U,0)$. In the right half-disk of radius $R$, the continuous subharmonic function $h_+=\max(h,0)$ vanishes on the diameter. The odd reflection of its arc values therefore needs no cutoff. As in Section~\ref{sec:base5}, the resulting Poisson extension majorizes $h_+$. For $0<r<R$, write $z=r e^{\ii\theta}$ and $t=r/R$. Subtracting the reflected kernels and dividing by $x$ gives
\[
 U_+(z)\le\E_\phi\left[
 \frac{(1-t^2) U_+(R e^{\ii\phi})}
 {|e^{\ii\phi}-t e^{\ii\theta}|^2|-e^{-\ii\phi}-t e^{\ii\theta}|^2}\right].
\]
Real gains make the outer function even in $\phi$. Average the kernel at $\phi,-\phi$. For $p=|\sin\theta\sin\phi|$ the two denominators, in some order, are
\begin{align*}
 (1-t^2)^2+4t^2(\sin^2\theta+\sin^2\phi)\pm4t(1+t^2)p
 \ \ge\ (1-p)(1-t^2)^2+p(1\pm t)^4.
\end{align*}
Convexity of reciprocal bounds the average by the larger endpoint value in $p$, namely $(1+6t^2+t^4)/(1-t^2)^3$. Write $P_j=\E_\theta U_+(r_j e^{\ii\theta})$. With $t=1/4$,
\begin{equation}\label{eq:kernel}
 U_+(r_j e^{\ii\theta})\le K P_{j+1},\qquad K=5648/3375.
\end{equation}
The final radius $r_N\ge1$ enters only the proof. Section~\ref{sec:copies} implies $P_N\le 2Sr_N$.

\subsection{A good draw pays for its scale}\label{sec:scale}
For a fixed copy choose a leading right singular frame $V_*$ by a fixed measurable convention from $F(z)$ alone, independently of $Q_1$ conditional on $z$. Write $D=-\log|\det(V_*^*Q_1)|$. Let $\vol(Y)=\sqrt{\det(Y^*Y)}$. Projection onto the corresponding left frame contracts volume, so
\[
 \log\vol(F Q_1)\ge\log V(z)-D,\qquad \E[D\mid z]=L .
\]

This is the projection and initialization identity of Section~\ref{sec:base6}, conditional on $z$.

The one-step log-volume of $(I+z A_t)Q_t$ is bounded by
\[
 xg_t+\frac{|z|^2}{2}\tr(Q_t^* A_t^2 Q_t)
\]
by $\log\det B\le\tr(B-I)$ on its Gram matrix. Log-volumes add through QR. Summing and using $|z|^2+\Rea(z^2)=2x^2$ gives the decisive cancellation
\[
 \Reg^{\rm frac}:=\Lambda-\sum_t g_t
 \le -U(z)+Sx+D/x .
\]
Set $\alpha=\sqrt{8\beta/T}/d$. Call a draw successful if
\begin{equation}\label{eq:success}
 \Reg^{\rm frac}+j\log(4)/\alpha\le9W .
\end{equation}
The extra term in~\eqref{eq:success} accounts for the smaller prior at larger radii. For $y=4^j$,
\[
 \frac{j\log4}{\alpha W}\le\log y,\quad
 \E[Sx\mid j]=\frac{8Wy}{3\pi},\quad
 \E[D/x\mid j]=\frac{4W}{\pi y}.
\]
The first estimate uses $L/d\ge1/4$ and $\beta>1$. The others integrate the phase density. None requires a spectral gap.

\subsection{Probability of a successful draw}\label{sec:success}
Let $s_j$ be the probability of success given $j$. On failure,
\[
 U_+\le (Sx+D/x+j\log4/\alpha-9W)_+ .
\]
On success apply the uniform kernel estimate~\eqref{eq:kernel}. Thus
\begin{equation}\label{eq:recursion}
 P_j\le K P_{j+1}s_j+M_j W4^j,\qquad M_0=4/\pi,\quad M_{j\ge1}=19/20 .
\end{equation}
At $j=0$ use $Sx\le W$. At $j\ge1$, the expected positive part divided by $W y$ is at most $8/(3\pi)+4/(16\pi)+e^{-10}<19/20$, since $(\log y-9)_+/y\le e^{-10}$.

\paragraph{Small initial mean.}
If $P_0<5W$, Section~\ref{sec:copies} gives $\E[U_-\mid j=0]\le P_0$. Markov's inequality applied to $U_-+Sx+D/x$ gives
\[
 s_0\ge1-\frac{5+20/(3\pi)}{9}>1/6 .
\]
Since $j=0$ has mass $1/H_N$, the unconditional success probability is at least $1/(6H_N)$.

\paragraph{Large initial mean.}
Otherwise let $a\ge1$ be the first index with $P_a<A W4^a$ for $A=9/4$. It exists because $P_N\le2W4^N$. Set $M'=19/20$. Multiply the lower bounds from~\eqref{eq:recursion} on $s_j$ over $j<a$. All denominators are positive by that same recursion. This gives
\[
 \prod_{j<a}s_j\ge
 \left(\frac{1-M'/A}{4K}\right)^a
 \frac{5-4/\pi}{A-M'}.
\]
Indeed the first numerator is at least $(5-4/\pi)W$ and each later one at least $(1-M'/A)P_j$. To see the cancellation, divide each factor by $KP_{j+1}$ and telescope $P_1,\dots,P_{a-1}$. The remaining denominator satisfies $P_a<AW4^a$. The last ratio exceeds $e$. Applying AM--GM to $s_j/(j+1)$, and using $(a!)^{1/a}\le(a+1)/2$ and $e^{1/a}\ge1+1/a$, gives
\[
 H_N\Pp\{\text{success}\}\ge
 \sum_{j<a}\frac{s_j}{j+1}\ge\frac{2(1-M'/A)}{4K}>\frac16 .
\]

\subsection{From good draws to real actions}\label{sec:actions}
\begin{proof}[Completion of Theorem~\ref{thm:confidence}]
For the $M$ independent copies set
\[
 Z_*=\sum_{i=1}^M4^{-j_i},\qquad \pi_i=4^{-j_i}/Z_* .
\]
Use the exponential weights of Section~\ref{sec:experts} on all fractional rewards with the rate $\alpha$ from Section~\ref{sec:scale}. With fresh independent draws at every round, sample a copy from its current weights, then a real rank-$k$ projector with mean $\Rea(Q_t Q_t^*)$ for that copy.

\paragraph{Real rounding.}
Write $Q_t=B+\ii C$. The real matrix $BB^\top+CC^\top$ is a contraction of trace $k$. Use a thin singular decomposition of $[B\ C]$. Lay intervals of lengths equal to squared singular values end to end along $[0,k)$. With a uniform offset in $[0,1)$, select the $k$ intervals hit by that offset plus $0,\ldots,k-1$. Each interval has length at most one, so every selected column is distinct and each marginal probability equals its interval length. Play the corresponding real left singular frame.

\paragraph{Three failure events.}
Section~\ref{sec:success} implies that the probability no copy succeeds is at most $e^{-M/(6H_N)}\le\delta/3$. Also $\sum_{j\ge0}4^{-j}/(j+1)\le2$, so $\E Z_*\le2M/H_N\le14\beta$. With probability at least $1-\delta/3$, $Z_*\le42\beta/\delta$. On both good events use the successful copy in the exponential-weights bound~\eqref{eq:weights}, now with reward range $[0,d]$. Its scale penalty is already covered, so fractional regret is at most
\[
 9W+\frac{\log(42\beta/\delta)}{\alpha}+\frac{\alpha d^2 T}{8}.
\]
Finally condition on all copy seeds. Fresh sampling never affects a copy or its fractional rewards, so the sampled gains are conditionally independent. Hoeffding adds at most $d\sqrt{T\beta/2}$ except with probability $\delta/3$. A union bound and substitution finish the proof.
\end{proof}
All copies need products every round. The storage bound uses an implicit representation of a large action by its missing subspace. Materializing an explicit $n\times k$ output can require another $O(nk)$ words. This oracle is stronger than receiving the current action's products alone.

\section{A stress test for the real Oja law}\label{sec:stress}
We simulated 764,411,904 normalized Oja steps in 1,728 trajectories. We used three horizons, $\epsilon\in\{1/16,1/4,1/2\}$, eight initial lines at angles $j\pi/8$, and eight fixed choices of $U$. The four covered values were $\epsilon,\sqrt\epsilon,(1+\epsilon)/2,1$. The others were $\epsilon$ times $1/16,1/4,1/2,0.9$. Endpoint one is a deterministic boundary check.

\begin{table}[!h]
\centering
\begin{tabular}{rrrrr}
\toprule
$T$ & $\epsilon$ & Bound & Smallest regret & Largest regret\\
\midrule
16,384 &1/16&$-1{,}467.1$&16.6&197.0\\
 &1/4&$-1{,}275.1$&151.0&374.6\\
 &1/2&$-1{,}019.1$&495.2&663.2\\
\addlinespace
262,144 &1/16&$-5{,}848.0$&458.4&1,648.5\\
 &1/4&$-2{,}776.0$&4,132.0&4,392.1\\
 &1/2&1,320.0&8,198.9&9,330.6\\
\addlinespace
1,048,576 &1/16&$-10{,}337.6$&4,237.7&5,343.2\\
 &1/4&1,950.4&16,055.0&17,223.9\\
 &1/2&18,334.4&32,165.3&33,847.3\\
\bottomrule
\end{tabular}
\caption{Regret and the bound of Theorem~\ref{thm:interval}
for covered draws on the tilted stream.}
\label{tab:stress}
\end{table}
Table~\ref{tab:stress} gives the ranges over covered draws for the tilted construction. All 288 covered cases passed. The bound is positive in only 96. At the largest horizon and $\epsilon=1/2$, removing the tilt produced regrets from $-240.4$ to 778.7. Adjacent cancelling pairs produced 54.5 to 540.9.

\begin{figure}[!h]
\centering
\begin{tikzpicture}[x=10.6cm,y=.0073cm,font=\small]
\fill[ink!6](.5,-500) rectangle (1,76);
\foreach \y in {-500,-400,-300,-200,-100,0}
{\draw[black!14](0,\y)--(1,\y);\node[left] at (0,\y){$\y$};}
\draw[black!50] (0,0)--(1,0);
\draw[black!50] (0,76)--(0,-500)--(1,-500);
\foreach \x in {0,0.25,0.50,0.75,1}
{\draw (\x,-500)--(\x,-512) node[below] {$\x$};}
\node[above right] at (0,81){Regret in thousands};
\node[below right] at (1.025,-505){$U$};
\draw[ink,dashed] (.5,-500)--(.5,76);
\node[ink] at (.75,-220){$U\ge\epsilon$};
\node[ink] at (.75,-272){Theorem~\ref{thm:interval} applies};
\fill[warm] (0.03125000,-467.67532103) circle[radius=2.25pt];
\fill[warm] (0.12500000,-392.68300017) circle[radius=2.25pt];
\fill[warm] (0.25000000,-179.36028395) circle[radius=2.25pt];
\fill[ink] (0.45000000,33.43509713) circle[radius=2.25pt];
\fill[ink] (0.50000000,33.35897516) circle[radius=2.25pt];
\fill[ink] (0.70710678,32.90746795) circle[radius=2.25pt];
\fill[ink] (0.75000000,32.83887696) circle[radius=2.25pt];
\fill[ink] (1.00000000,32.22549028) circle[radius=2.25pt];
\end{tikzpicture}
\caption{Eight fixed choices of $U$ on one stream, with $\epsilon=1/2$, $T=2^{20}$ and initial direction $(1,0)$. Large negative values outside the covered interval illustrate why the mean can be misleading. The spacing is numerical. The points have no sampling weights.}
\label{fig:stress}
\end{figure}
\paragraph{Outside the interval.}Figure~\ref{fig:stress} shows all eight steps for one starting direction. 
Regret was 32,225.49 at $U=1$ and $-467{,}675.32$ at $U=\epsilon/16$. These are two paths on the same input. The grid is neither a frequency estimate nor a proof of the universal statement. Theorem~\ref{thm:probability} controls the probability through the exact distribution of $U$.

\section{Tests on language-model activations}\label{sec:base12}
This experiment concerns Theorem~\ref{thm:played}. It does not measure the confidence ensemble.
Can a better worst-case rate improve a real subspace tracker? We fixed one value head and an explicit empirical target before computing the new activations. The answer on this panel was negative.

\head{Streams.}We reconstruct earlier exclusions of 384 TinyStories prefixes, 64 worked arithmetic inputs and 64 drawing programs. In each source~\cite{data} we take the next 80 eligible distinct 96-ID sequences in order. All contain a leading special token. We evaluate the first two LFM2-8B-A1B blocks~\cite{model} in binary32 and apply the third block's value projection after input normalization. The first 64-coordinate value head is fixed. The native projection agrees exactly on the first calibration batch.

Each group $X$ of 16 consecutive vectors gives the uncentered gain $X^\top X$ divided by its largest eigenvalue or, separately, its trace. A zero matrix stays zero. There are six rounds per prompt. The first 16 prompts per domain give 288 calibration rounds. The remaining 64 per domain give 1,152 test rounds in blocked order (stories, arithmetic, drawing) or a cyclic interleaving that keeps each prompt intact. Domains and templates can repeat structure. These are fixed tests, with order variants using the same inputs.

\head{Controls.}At both ranks we use Algorithm~3 of~\cite{bghs} with its Theorem~3 or 4 base,
\[
 \eta=\min\left\{1,\sqrt{\frac{(k/D)(1+\log(n/k))}{T(1+\log T)}}\right\},
 \qquad D=\begin{cases}k & \text{spectral},\\1 & \text{trace}.\end{cases}
\]
Compare the fixed step $\eta$ and randomized step $\eta/U$ for one uniform $U$ per run. Even at rank one this experiment uses the rank-$k$ tuning. Section~\ref{sec:stress} uses the distinct Algorithm~1 tuning. For the main control choose real Oja's step by mean reward over eight calibration seeds from
\[
 0.01,\quad 0.03,\quad 0.1,\quad 0.3,\quad 1,\quad 3,\quad 10 .
\]
Also combine two independent real trackers at the best two rates by exponential weights on past reward with learning rate $\sqrt{8\log(2)/T}/D$. This control needs both frames' products.

\head{Decision.}Use 32 fresh paired seeds. The primary played method uses $r=\min\{1/2,\sqrt{3L/(5DT)}\}$. The target was 5\% lower mean regret than both tuned controls for blocked, spectral, rank four, requiring positive control regrets. The test concerns captured energy alone.
\subsection{The held-out comparison}\label{sec:base13}
Mean regret over 32 paired seeds is shown below. Lower is better. The first row is primary. The two normalizations yield different units. Fixed uses the base step. Random uses the single heavy-tailed real step of~\cite{bghs}. Tuned is the calibration winner. Mix is the two-tracker control. Played is the sampled real action of Section~\ref{sec:base3}.
\begin{center}\small
\begin{tabular}{llrrrrrr}
\toprule
Scale & Order & $k$ & Fixed & Random & Tuned & Mix & Played\\
\midrule
Spectral & Blocked & 4 & $243.75$ & $58.08$ & $-106.39$ & $-89.29$ & $191.34$\\
Spectral & Cyclic & 4 & $309.65$ & $161.11$ & $38.00$ & $46.15$ & $266.46$\\
Trace & Blocked & 4 & $120.17$ & $42.20$ & $-37.85$ & $-31.43$ & $97.60$\\
Trace & Cyclic & 4 & $141.15$ & $75.66$ & $15.49$ & $18.93$ & $121.35$\\
Spectral & Blocked & 1 & $68.32$ & $16.90$ & $-18.73$ & $-31.84$ & $24.73$\\
Spectral & Cyclic & 1 & $125.18$ & $71.43$ & $17.10$ & $18.30$ & $82.14$\\
Trace & Blocked & 1 & $103.85$ & $48.44$ & $-13.13$ & $-10.08$ & $57.45$\\
Trace & Cyclic & 1 & $117.17$ & $67.98$ & $7.93$ & $7.28$ & $74.68$\\
\bottomrule
\end{tabular}\end{center}
\head{The target failed.}Tuned Oja and the mixture each beat the primary method on all 32 seeds. Both have negative mean regret, so the planned percentage comparison is undefined. Mean rewards are 1,481.22, 1,464.12 and 1,183.49 respectively. The best fixed projector earns 1,374.83 from total energy 3,126.75. Switching between source-specific subspaces can beat a single fixed subspace.

\head{Variation.}The primary regret has median 169.96, sample standard deviation 89.46 and range 96.78 to 547.79. Tuned Oja has standard deviation 1.46. The paired mean difference is 297.73 with standard deviation 89.35. These dispersions concern algorithm randomness conditional on this particular stream.

\head{What the comparison isolates.}Played improves on the small fixed base step in every row, yet loses on mean regret to the randomized real algorithm in every row. Reporting only the fixed baseline would reverse the practical conclusion.

\subsection{Varying the magnitude}\label{sec:base14}
\tagline{Prespecified diagnostics}
Replacing realized reward by its conditional mean along the same played trajectories gives 191.43 regret in the primary setting, close to 191.34. This calculation removes the current action's sampling deviation while retaining the effect of past random updates. An unrestricted linear complex tracker at its own radius of 0.04855 scores 92.97. The scalar exponential tracker scores $-13.26$ at radius 0.09710. These two use fractional expected rewards and two real products per column. They have different step magnitudes.

\tagline{Exploratory comparison at matched magnitudes}
After inspecting the primary results, we ran the same magnitude grid on real Oja, the unrestricted linear complex step and the played update. The original data split and random inputs were retained. The calibration winner for each method was 1. The table gives test regret in the original blocked order. The starred row is the primary played radius.
\begin{center}
\begin{tabular}{rrrr}
\toprule
Magnitude & Real & Complex linear & Played \\
\midrule
0.01 &440.03&497.18&495.88\\
0.03 &146.43&196.84&196.93\\
0.03071$^*$ &141.20&191.24&191.34\\
0.1 &$-44.72$&$-17.80$&2.51\\
0.3 &$-110.77$&$-93.28$&$-22.38$\\
1 &$-106.39$&$-91.52$&37.46\\
3 &$-64.76$&$-47.01$&61.23\\
10 &$-3.29$&9.41&67.25\\
\bottomrule
\end{tabular}
\end{center}
At the small primary magnitude, the two complex methods are close. At magnitude 1 their difference is 128.98. Increasing the step accounts for part of the initial gap, but the played update still loses substantially. Matching magnitude does not match the real part of each complex step. Values above $1/2$ are outside the played theorem's deterministic rank safeguard. No cell failed numerically. Choosing the best test row retrospectively would invalidate the calibration comparison.

\subsection{Numerical checks and limits}\label{sec:base15}
\head{Independent reconstruction.}A second teacher extraction using the same code and fresh model execution produced byte-identical arrays and records. An independent implementation then used those arrays to reproduce the nine score series in all eight configurations. It verified 2,304 totals, 13,824 per-prompt summaries and 294,912 played frames. The largest absolute discrepancy in cumulative reward was $8.19\times10^{-12}$. The minimum measured update singular value in the played trial exceeded 0.94.

\head{Checks on the mathematical argument.}The script \texttt{checkproof.py} uses small commuting and noncommuting examples, including zero and repeated gains. It evaluates 120 arc inequalities and 24 conditional settings. Minimum computed slack was above $-4\times10^{-15}$. The arc refinement changed a value by up to $5.36\times10^{-12}$. These checks can expose sign and constant errors. They cannot establish the theorem.

\tagline{A numerical exception matters}
The experiment's generic solver in \texttt{online.py} rejects nearly null Takagi values at ranks above one. A valid two-column example triggers that guard. In strict error mode an unused division at $q=u=1$ also raises. The locked runs encounter neither failure. They use a real-column threshold of $10^{-13}$. We keep that implementation unchanged for replication.

The separate \texttt{stable.py} handles a null space explicitly and evaluates the disk factors using half angles. The identity
\[
 1-q=\frac{2s(s-b)}{h(h+s+b)}
\]
avoids subtracting two quantities near one. Across 75 synthetic frames its maximum measured action orthogonality error was below $1.47\times10^{-15}$. At the stress point $s^2-b^2=10^{-12}$ and angle $2.5\times10^{-13}$, the original lift differed from the prescribed one by about $3.77\times10^{-4}$. The revised calculation tracked the stored input, but rounding that input still shifted the result by about $5.7\times10^{-6}$.

\head{Limit.}These observations justify separating mathematical real arithmetic from the binary64 code. The alternative solver also uses a numerical rank threshold. Neither implementation has a uniform finite-precision guarantee.

\section{Prior art and limits}\label{sec:prior}
\paragraph{Quantifiers in lower bounds.}
Zheng~\cite[Theorems~1 and~2, Lemma~4 and Section~7]{zheng} gives an oblivious two-dimensional stream for a specified real step. At small steps a periodic sequence defeats every initial direction. The separation between a growing additive comparator and a product with unit-modulus eigenvalues is already explicit there. Zheng also treats certain deterministic schedules and gives a four-round example with cancelling pairs.

Here the realized step is hidden. Theorem~\ref{thm:interval} controls $[s,s/\epsilon]$ with a single stream. Local stability near a designed step alone would not control this growing ratio. The dependence of both the comparator gap and the finite-horizon error on the interval matters for Theorem~\ref{thm:probability}.

\paragraph{What follows from previous work.}
The lower bound on the probability of success follows from~\cite{bghs} and the range of regret. The construction supplies the opposite bound. The master comparison is elementary~\cite{guzman,gofer}. We make no assertion for arbitrary selection policies, a continuous ensemble, adaptive steps, or Algorithm~2 of~\cite{bghs}.

\paragraph{The joint confidence and resource guarantee.}
Carmon et al.~\cite[Corollary~4]{carmon} already give the rank-one confidence rate. Their implementation can query the accumulated matrix. Our products access only the current matrix. Nie et al.~\cite[Corollary~5.5]{nie} give the full-information spectral benchmark. Storing a dense sum can be competitive when $kM$ is large relative to $n$.

Theorem~2 of~\cite{bghs} states the confidence result for rank one. Its multiscale argument suggests a higher-rank extension with the original logarithms by using the volume and initialization estimates of their Section~5.2 in Lemma~11. Our proof of Theorem~\ref{thm:confidence} does not assume such an extension. Our improvement uses a complex state, harmonic sampling, a reflected positive-part estimate and a prior depending on the sampled scale. We do not establish necessity of the iterated logarithm or optimality for trace gains.

\paragraph{Precision and interpretation.}
The proofs assume exact arithmetic. Binary64 streams and 155-digit matrix powers test selected cases only. Adaptive input streams, uniform finite-precision bounds and the optimal number of product queries for a confidence guarantee remain outside these results.

\clearpage
\section{Reproducibility}
The supplement separates the played algorithm and activation tests in \texttt{played/} from the Oja stress test and the ensemble in \texttt{confidence/}. The second directory includes the full direct grid, high-precision checks, an implementation of the ensemble, a dense check of its actions and updates, and tests of the kernel estimates. Its inputs are synthetic. Recreating activations requires the public assets cited below. We exclude model weights and source texts.

\end{document}